\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=0.95in,vmargin=0.85in]{geometry}
\usepackage{amsmath,amssymb,amsthm,hyperref}
\allowdisplaybreaks[1]
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\newtheorem{theorem}{Theorem}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}

\title{Local-phase-stable reflection negativity\\ in the quadratic lattice \(3450\) model}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{23 December 2026 \quad (Rev.\ 1; not submitted)}
\begin{document}
\maketitle
\begin{abstract}
We construct two negative electric-field reflection directions in the spatially uniform
quadratic zero-flux Wilson-overlap \(3450\) model on the unit square AP/AP torus.
Both holonomy angles are integrated with the complex chiral weight and all nonstatic
lattice frequencies are retained. The Rayleigh values are bounded above by
\(-c a^{24}\) on a two-dimensional subspace detected by fourteen physical windows.
A certified six-degree moment witness supplies the sign. The scaled Gram is
unchanged by gauge-invariant, translation-invariant, reflection-compatible phase
changes that fix the flat weight and have uniformly exponentially local mixed
derivatives. A toron-dependent nonlocal phase that fixes the same flat weight can
reverse the sign of the constructed witness, without establishing positivity for
other tests. The conclusions concern the quadratic model, not the full
non-Gaussian integral or a nonzero negative norm in the continuum.
\end{abstract}
\section{Question and result}
Reflection on the free Dirac algebra and its subalgebras is a different question
from the sign of a neutral observable after chiral gauge integration.
Free overlap reflection positivity is established in \cite{KU}; work on the Weyl
reflection algebra \cite{LS} does not by itself fix a bosonic Gram in the
phase-weighted gauge integral. The torus determinant comparison in \cite{NN}
does not determine finite-spacing reflection signs. We ask whether a sign defect
survives both holonomy integrations for a specified quadratic model, and whether
it is an artifact of selecting one local phase.

Fix even \(N\), \(a=1/N\), Wilson mass \(m_0=1\), gauge coupling one, AP/AP
fermions, and zero magnetic flux. The charged chiralities are
\((q,\chi)=(3,+1),(4,+1),(5,-1)\). Neutral factors cancel. The real
electric tests are spatially uniform; time windows lie a fixed physical distance
from both reflection faces. By the quadratic model we mean expansion in the
zero-mean spatially uniform gauge perturbation about each flat toron, followed
by Gaussian integration of those nonzero modes and integration of the two flat
torons. In particular, this is not Gaussian truncation with a claimed error for the
full admissible-field integral.

\begin{theorem}\label{thm}
For the local zero-flux measure constructed in Section~\ref{sec:measure}, the
quadratic electric reflection form has a two-dimensional subspace on which its
Rayleigh values are at most \(-c a^{24}\) for all sufficiently large even \(N\).
Two filters on fourteen translated physical windows give a strictly negative
definite limit after scaling their Gram by \(a^{-24}\).
Every relative phase in the locality class of Section~\ref{sec:phase} leaves
this limiting Gram unchanged. Dropping locality permits a phase that reverses
the limiting sign for these tests despite preserving the flat weight.
\end{theorem}

\section{Nonstatic interpolation and the moving pole}\label{sec:pole}
Write \(h_i=\theta_i/(2\pi)\). Internal momenta are
\(p=2\pi(j+1/2+q h_x)/N\), \(z=2\pi(l+1/2+q h_t)/N\).
For one spatial momentum the symbol, gap and chiral projector are
\[
 \begin{aligned}
 H&=b\sigma_3+\sin z\,\sigma_1+\sin p\,\sigma_2,\quad
 b=1-\cos p-\cos z,\\
 \omega^2&=1+2(1-\cos p)(1-\cos z),\quad P=(1+\chi H/\omega)/2 .
 \end{aligned}
\]
Let \(M=1-P\), let \(e\) have \(\sigma_3 e=\chi e\), and set
\(Q=Pee^*/(e^*Pe)\). In the nonzero external-frequency vertex define
\(B=P(p,z+j)\), \(C=1-B\), \(R=Q(p,z+j)\), \(v=\omega(p,z+j)\) for
\(j=\pm k\). With \(V_1=\sin p\,\sigma_3+\cos p\,\sigma_2\) and
\(V_2=\cos p\,\sigma_3-\sin p\,\sigma_2\), put
\[
 L=\chi(MV_1B+PV_1C)/(\omega+v),\qquad
 L'=\chi(CV_1P+BV_1M)/(\omega+v).
\]
The one-mode negative log determinant Hessian before the charge factor is
\begin{align}
 f(p,z,k)={}&-\Tr[Q\chi M V_2 P/(2\omega)]\nonumber\\
 &-\tfrac12\sum_{j=\pm k}
 \Tr Q\{\chi M(V_1L'-LV_1)P/\omega-LL'-LRL'Q\}.
 \label{eq:vertex}
\end{align}
To obtain it, differentiate \([H,P]=0\) once and twice, retaining the
$\chi$ in the signed band gaps. For a Kato frame \(U\),
\(U'=P'U\) and \(U''=((1-P)P''-(P')^2)U\); differentiation of the
output-component determinant gives the two trace terms before expansion.
The two Fourier coefficients share unit weight when distinct. At Nyquist the
coincident pair represents one real standing wave of unit weight. A physical
unit-RMS real source shifts the link angle by \(qa\) times the waveform;
\(a^2 N^2=1\) gives \(q^2\) times the momentum average of
\eqref{eq:vertex}. The accompanying independent dense-projector check covers
both chiralities and Nyquist; the proof does not rely on numerical differentiation.

Set \(E(p)=\operatorname{arsinh}(\sin p)\).
The only nonremovable low-\(p\) chart pole is
\(z_p=\ii\chi E(p)\). Indeed the possible zeros come from
\((\omega+b)(\omega-b)=\sin^2 p+\sin^2 z\). Near \(\pi\) they are
removable because \(b>0\), and near zero the ratio
\((\chi\sin z+\ii\sin p)/(\omega+b)\) cancels the opposite candidate.
For \(|p|<.40\) take the periodic cylinder bounded by
\(\Im z=\pm.55\); for \(|p|>.36\) take \(\pm.25\).
For \(|\Im k|<.05\), \(\Re\omega^2\) and the shifted bound are
positive on the larger relevant strip, since
\(1-4(\cosh .60-1)>0\).
In the high-\(p\) strip a candidate with \(|\sin p|\leq\sinh .30\)
is near spatial \(\pi\) and also has \(b>0\). All boundary integrands
are uniformly bounded on closed external substrips.

With \(\phi=\pi+q\theta_t\) and \(K_N(z)=\tfrac12\cot[(\phi-Nz)/2]\),
the low-\(p\) average at nonzero lattice \(k\) is
\[
 -\oint_{\mathcal C} f K_N\,\frac{\dd z}{2\pi\ii}
 +K_N(z_p)\mathcal R(p,k),\qquad
 \mathcal R(p,k)=\oint_{\mathcal C}f\,\frac{\dd z}{2\pi\ii}.
\]
The high-\(p\) average only uses the first term. The sampling-pole residue is
\(-1/N\), and the shifted chart poles share the same cotangent value
at lattice \(k\). At Nyquist the two shifts coincide across summands,
not as multipliers within a summand. This boundary formula analytically interpolates
the nonstatic values; it does not identify its \(k=0\) value with the static
Hessian. At coalescence the summed contour residue is analytic in \(k\).
Conjugation by \(\sigma_3\) and \(z\mapsto-z\) makes the boundary integrand
at \(p=0\) even after summing the external signs. This yields
\(\mathcal R(0,k)=0\) and, by Cauchy estimates and \(k\)-parity,
\(\mathcal R(p,k)=O(|p|)\) and
\(\mathcal R(p,k)-\mathcal R(p,0)=O(|p||k|^2)\).
After replacing \(K_N\) by its half-plane constants, the vacuum contours agree
on the overlap by deformation to the real-time momentum circle for nonzero \(p\).
Their analytic continuations agree there too.

The two contributions to the pole shift can be computed at \(k=0\) in
this dynamic interpolation. For the vacuum integrand the time average of the log
of the nonzero \(e\)-component modulus is analytic near \(p=0\) plus
\(|E(p)|/2\): factor \(\omega+b\) by \(\cosh E-\cos z\), whose mean logarithm
is \(|E|-\log 2\). The regular negative second derivative has cusp \(+|p|\),
since \(E=p-p^3/3+O(p^5)\). Its circle integral is one, from the jump in
the first derivative of the log modulus. Thus \(\Pi_\infty(0)=25/\pi\).
The cusp gives Fourier coefficients \(-1/(\pi n^2)+O(n^{-4})\);
the residual fourth distributional derivative is a finite measure.
The corresponding spatial alias is
\(-2\pi q^2 a^2 B_2(\{1/2+q h_x\})+O(a^4)\),
where \(B_2(u)=u^2-u+1/6\).

For the heat part, in the \(e\)-chart write the component ratio as \(r\)
and its analytic dual as \(s\). The horizontal component derivative is
\(-s\,\partial_p r/(1+sr)\). At the simple pole of \(r\) it has principal
part \(-z_p'/(z-z_p)\). Thus the negative second derivative's simple
residue is \(z_p''=-2\ii\chi p+O(p^3)\). For
\(\sigma=\chi\sgn p\), subtracting the half-plane constant from \(K_N(z_p)\)
gives \(-\ii\sigma/[1+\exp(N|E|+\ii\sigma q\theta_t)]\).
This fixes the relative sign to the complex flat weight. Uniform bounds use
\(|\mathcal R|=O(|p|)\) and
\(|K_N-\mathrm{const}|\le(\exp(N|E|)-1)^{-1}\).
The spatial grid for \(Np\) has fixed \(2\pi\) spacing. Replacing \(N|E|\)
by \(|Np|\) incurs \(O(a^2|Np|^3)\) in the exponent, multiplied by a derivative
bounded by \(e^u/(e^u-1)^2\); the resulting \(a^4\) majorant is bounded
at zero and summable at infinity. Substituting \(\mathcal R(p,0)\) at
\(k=O(a)\) also costs \(O(a^4)\) after summation. These estimates are uniform
as a toron approaches a zero; the exact zero itself may be removed from the
integral.

With \(m=5/\sqrt{\pi}\), \(P_j=2\pi(j+1/2+qh_x)\), define
\begin{align}
 T&=-2\sum_{q,\chi,j}\frac{q^2 |P_j|}
 {1+\exp(|P_j|+2\pi\ii\chi\,\sgn(P_j)q h_t)},\\
 X&=\frac{T-2\pi\sum_q q^2 B_2(\{1/2+qh_x\})}{16m}.
 \label{eq:X}
\end{align}
The interpolated polarization \(\Pi_a\) differs from \(\Pi_\infty\)
by \(O(a^2)\) on the closed strip: the vacuum term is continuous with one
bounded derivative jump and the thermal estimate above is uniform.
For \(k=O(a)\) the difference is \(16m a^2 X+O(a^4)\). The denominator
\(D_a(k)=4a^{-2}\sin^2(k/2)+\Pi_a(k)\) can have zeros on a fixed closed
substrip only for \(k=O(a)\), from boundedness of \(\Pi_a\).
Rescaled Rouch\'e and evenness give the simple pair \(\pm\ii a m_a\).
For the common vacuum pole \(\mu_a\) from the same dispersion with
\(\Pi_\infty\), the derivative in the mass parameter is \(-2m+O(a^2)\);
hence \(m_a=\mu_a+8a^2 X+O(a^4)\) uniformly. This uses the lattice
vacuum pole, not \(m\).

\section{The flat complex weight and the local measure}\label{sec:measure}
The flat limiting weight is
\begin{equation}
 W=\prod_{q,\chi}\sum_{n\in\mathbf Z}
 \exp[-\pi(n+qh_t)^2+2\pi\ii\chi n qh_x] .
 \label{eq:w}
\end{equation}
Here the choice of phase is fixed at the trivial toron.
For clarity, one can obtain uniform convergence to this weight without dividing
at Dirac zeros. In unit-period free-symbol coordinates let \(G\) be the
zero-mean Green function with \(\Delta G=2\pi(\delta_0-1)\).
The difference of the positive component log modulus and \(G\) has a
conormal \(O(r^2)\) remainder at the origin; the Berry chart form
plus \(\chi *\dd G\) has a conormal \(O(r)\) remainder.
These follow by factoring the quadratic zero of \(\omega+b\);
the chart ratio has phase \(\arg(\chi z+\ii p)\) to leading order.
Each remainder has derivative bounds \(O(r^{m-j})\) for degree \(m=2,1\).
Dyadic integration by parts then gives two-dimensional Fourier decay
\(O(|n|^{-4})\), \(O(|n|^{-3})\) respectively.
AP sampling sums the Green term exactly as a Fourier distribution, producing
the toron Green centered at the AP zero; the residual aliases have sizes
\(O(N^2N^{-4})\), \(O(NN^{-3})\) including the Berry pullback.
The Berry remainder means vanish by momentum reflections.
For each theta factor of \eqref{eq:w}, the log modulus is the same shifted
Green plus a constant by the single simple theta zero and periodicity.
Its phase derivative equals \(\chi *\dd G_{\rm AP}-2\pi\chi t\,\dd x\)
in single-species coordinates. The extra term cancels in the product since
\(\sum\chi q^2=0\). The gapped projector gives exponentially small
nonzero aliases in the combined flat Berry curvature; its mean cancels
by the same anomaly-free combination, since all charges use the same symbol.
The zero-mean coexact correction makes the relative connection flat.
For each generator loop based at zero, transverse AP momenta pair with
their negatives and cancel the Berry phase. The endpoint momentum permutation
acts across an even number of transverse blocks and has determinant sign \(+1\).
The curvature coefficient is even in each toron coordinate, so the coexact
correction has zero tangential component on these base axes.
Thus both relative holonomies are trivial. Comparing magnitude and phase on
bounded-length paths avoiding the zeros gives uniform absolute convergence
including the zeros. This does not assert that the raw Berry holonomy at
nonbase torons is trivial.

We use a local extension of that flat section. Here are the construction and
the matching needed by the quadratic claim. The infinite-volume anomaly
classification in two dimensions \cite{FSW} leaves a constant, a linear field
strength, and a local divergence. The vacuum constant is zero and the
coefficient of the linear term applied to \(U^q\) enters the gauge variation
as \(\chi q^2\) times its unit-charge value. Hence the combined
anomaly is \(\operatorname{div} k_\infty\).
For the infinite field use
\(J_\infty=H\Omega_\infty+\dd B\),
\(B(A)=\int_0^1\langle A,k_\infty[sA]\rangle\dd s\),
where \(H\) is radial homotopy as in the local-current construction
of \cite[Secs.~5--6]{Luscher}. With gauge vector \(V_\lambda=-\dd\lambda\)
and \(\iota_V\Omega=-\dd\mathcal A_\lambda\), the contraction of the
two terms gives
\(\int_0^1 s\,\partial_s\mathcal A_\lambda(sA)\dd s+
\int_0^1\mathcal A_\lambda(sA)\dd s=\mathcal A_\lambda(A)\).
Cartan then gives invariance, and \(\dd J_\infty=\Omega_\infty\).
A tree gauge rooted at each output link expresses its potential in local
field strengths with at most polynomial growth in the distance of the input.
The exponential kernel estimates absorb those factors; the root can be
chosen independently for each coefficient. Reflections exchange complementary
projectors: for time reflection, conjugate the reflected Wilson symbol by
\(\sigma_1\) to obtain minus the symbol on the reflected links.
Thus the curvature and subtracted gauge anomaly are odd, and symmetrizing
the current to be odd preserves both equations. Translations and both axis
reflections force the vacuum covector to vanish.

On the zero-flux torus the coexact inverse Laplacian determines a
zero-average potential from the plaquette fields. Removing it leaves a
flat representative, determined by the two Wilson loops up to based gauge.
The flux-field fiber is convex for sufficiently small fixed admissibility.
With periodized \(J_\infty\), let \(\Omega_r,\mathcal A_r\) denote the residual
curvature and gauge anomaly. If \(\lambda_r\) is the vertical one-form
equal to the residual anomaly on gauge vectors, then
\(\mathcal T=\Omega_r-\dd\lambda_r\) is basic and closed by Cartan.
For projection \(\pi\) to the torons, flat inclusion \(i\), and fiber homotopy
\(H_{\rm fib}\) at fixed torons,
\[
 J_N=J_{\infty,\mathrm{per}}+\lambda_r+\pi^* J_H+H_{\rm fib}\mathcal T,
 \qquad
 \dd J_H=i^*\mathcal T,\quad
 \dd H_{\rm fib}\mathcal T=\mathcal T-\pi^*i^*\mathcal T .
\]
This restores the curvature and Ward identity exactly. The finite repairs
and their fixed-order derivatives are polynomial times exponentially small:
a polynomial expansion of the gapped Wilson sign has geometrically decaying
tails and a term that distinguishes the periodized from the finite kernel
must wind a distance at least \(N\). AP images have unit modulus.
The inverse Laplacian and smooth splittings cost polynomial factors only.
The relative connection is flat; the base toron loops have the trivial
relative holonomies just checked, and on a gauge loop the covariant frame
returns to itself after matching the output-basis gauge character.
The constant stabilizer cancels between equal-rank spaces in the zero-index
sector. Thus the repaired connection yields the intended global section.

Along \(s A_x(t)\) at fixed Wilson loops, the vertical and flat repair
terms vanish and the fiber term vanishes by antisymmetry. The remaining
relative phase from \(J_{\infty,\mathrm{per}}\) is independent of the flat
torons (gauge on the infinite lift), translation invariant and
reflection odd. Its scalar, zero-mean linear term vanishes; its real symmetric
circulant Hessian is reflection even and therefore vanishes exactly.
Consequently the Gaussian Hessian is the radial Kato Hessian already
computed. The equality extends in the unnormalized section to its zeros.
No higher-order matching is asserted.

Finally the Gaussian-mode determinant can be compared with the one using
\(m^2\) and the same lattice dispersion. On the nonzero grid,
\(\hat\omega_n^2\ge16\min(n,N-n)^2\). The vacuum correction
\(O(k_n^2)\) costs \(O(a^2)\) per mode, and the toron-dependent \(O(a^2)\)
correction is summable against the inverse squared mode number.
The normalized holonomy weight thus converges in \(L^1\) to \(W/Z\).
To compute \(Z\), integrate \(h_x\) in \eqref{eq:w}.
The surviving plane \(3n_3+4n_4-5n_5=0\) has basis
\((3,4,5),(2,1,2)\) by their primitive cross product.
Integration in \(h_t\) and summation along the first basis vector give a
real Gaussian integral \(1/\sqrt{50}\); the second vector has unit squared
length transverse to the first. Hence
\(Z=\sum_{b\in\mathbf Z}e^{-\pi b^2}/\sqrt{50}>0\).

\section{Certified sign and the fourteen windows}
Set \(p_6(x)=x^6-1.425717x^4+0.491453x^2-0.028128\), with the stated
coefficients exact rationals. The proof needs the signed moment
\begin{equation}
 I=\int_{[-1/2,1/2]^2}\Re\{W p_6(X)^2\}\,\dd h_x\,\dd h_t
 \in[-8.798,-8.790]\times10^{-7}.
 \label{eq:I}
\end{equation}
The square in \eqref{eq:I} is not an absolute square.
For reproducibility, the companion certificate gives 242 resonance-aligned
Duffy triangles in the positive quadrant, multiplied by four by symmetry.
The \(270^2\) tensor rule on each triangle uses exact rational Legendre
root brackets with outward rounded weights. Its complete finite sum has
center \(-8.7936154219391617\times10^{-7}\) and arithmetic radius
\(<1.45\times10^{-13}\).
Degree-four Bernstein inequalities certify no nonremovable pole on the
one-coordinate outer ellipses of parameter \(3/2\) (208688 tests).
On the \(7/5\) ellipses the integrand is bounded by \(10^{65}\).
In particular at a removable radial corner the angular quotient is bounded
by \(1+.172/.005=35.4\), not by one: use the distance to the angular
pole excluded by the outer ellipse. Gauss exactness through degree 539 and
the Chebyshev coefficient estimate bound the full analytic quadrature error
by \(3.4\times10^{-10}\). Truncating the thermal index to \(-12,\ldots,11\)
and theta index to \(-10,\ldots,10\) adds less than \(10^{-13}\) on the real
domain; the first omitted thermal exponent is at least \(20\pi\).
Code and precise error budgets are supplied with this paper.

After electric reflection, away from contact the kernel uses
\(F_a=\Pi_a/D_a\): the electric covariance is \(1-F_a\) at nonzero modes
and the electric field is time-reflection odd. Subtract from \(F_a\) the
periodic pole term
\[
 c_a^{\rm res}\frac{\sinh(a m_a)}{\cosh(a m_a)-\cos k},\qquad
 c_a^{\rm res}=\ii\,\mathrm{Res}_{k=\ii a m_a}F_a(k).
\]
Both residues match and \(c_a^{\rm res}/a\to m/2\).
The analytic remainder is exponentially small between separated reflected
windows, by shifting the Fourier contour and summing its wrapped images
in the discrete Fourier transform. Its bound is
\(O(a^{-1}e^{-\rho\tau/a})\) when the window sums stay \(\tau>0\) from
both image boundaries. Restoring the true static value only adds a
time constant, annihilated by the zero-mean windows.

Use a discrete difference of one sampled smooth envelope and its exact
integer translates, with spacing \(h_a=d_N a\to h>0\).
The difference has zero sum, bounded normalized \(L^1\) norm and nonzero
limiting transforms at both signs of \(m\). Place two neighboring copies
of the same thirteen-tap symmetric filter on the fourteen windows.
Its Laurent polynomial is
\[
 Q_a\bigl((z+z^{-1})/2\bigr),\quad
 Q_a(v)=\epsilon_a^6 p_6((v-\cosh(\mu_a h_a))/\epsilon_a),\quad
 \epsilon_a=8a^2 h_a\sinh(\mu_a h_a).
\]
On either exponential branch it evaluates to
\(\epsilon_a^6[p_6(X)+O(a^2)]\) uniformly.
The two exponential vectors on the two shifted centers are independent,
and their limiting wrap factors and squared base transforms are positive.
Thus the Gram divided by \(\epsilon_a^{12}\) tends to \(I/Z\) times a
positive definite real matrix. Reflection conjugates the full weight and
kernel, so the integrated Gram is real symmetric. Bounded filter
coefficients and the exponentially small remainder give the Rayleigh bound
in Theorem~\ref{thm}. The \(L^1\) error in the flat weight need not be
\(o(a^{24})\): it multiplies the uniformly bounded normalized filter
kernel. In implementing the filter one must use the same \(h_a\) in both
translations and the center, and attain \(o(a^2)\) precision in the center
mass to test the unshifted polynomial.

\section{Stability under local phases, and its boundary}\label{sec:phase}
Let \(U_N(A)\) be a relative unit phase, equal to one on every flat
field, invariant under gauge transformations and translations, and
satisfying \(U_N(\Theta A)=\overline{U_N(A)}\).
Put \(J_e=-\ii U_N^{-1}\partial_e U_N\), where derivatives are in link-angle
coordinates. Assume, uniformly in \(N\) and the flat fields in question,
\[
 |\partial_f\partial_g J_e|
 \le C(1+\max\{d(e,f),d(e,g)\})^s
     e^{-\mu\max\{d(e,f),d(e,g)\}},\qquad \mu>0.
\]
At zero toron the scalar, real phase Hessian is symmetric circulant and time
reflection even, yet the relative phase is reflection odd. The Hessian
is therefore zero. At other flat torons the linear term is still constant
in time and vanishes on the zero-mean slice.

For each output \(e\), move the two flat twists by a gauge transform to
seams at distance at least \(N/4-O(1)\) from \(e\).
The gauge map at fixed toron does not depend on perturbations of the
individual link angles. Thus the \(\partial_f J_e\) in the constant and
seam representatives agree. A toron derivative differentiates at most
\(N\) distant seam links; the displayed hypothesis bounds it by
\(O(\mathrm{poly}(N)e^{-cN})\) uniformly in \(e,f\).
Integrating in the angles compares every Hessian to the zero-toron one.
After contracting a physical Fourier waveform on both indices, the same
polynomial-times-exponential bound holds for \(\delta\Pi_a\) on the entire
real nonzero grid. No complex continuation of this perturbation is needed.
On that grid \(|D_a|\ge c_0(1+\hat\omega^2)\), and likewise after changing
the Hessian, so the difference in the reflected electric kernels and in
the Gaussian normalizer is exponentially small up to polynomial factors.
The static constant still drops out. Thus the scaled Gram limit is unchanged.

For contrast, choose a smooth real toron function \(b_*(\theta_x,\theta_t)\)
supported near the trivial toron where \(\Re W>0\), invariant under proper
square rotations and odd under reflections. For example take a radial cutoff
times \(\sin\theta_x\sin\theta_t(\cos\theta_x-\cos\theta_t)\).
For the Maxwell action \(S_M=\frac12\|E\|^2\), multiply the weight by
\(\exp(\ii C a^2 b_* S_M)\), with \(C\) a fixed real number.
This phase is one on flat fields and reflection compatible, but depends
nonlocally on the global torons. It replaces the Maxwell coefficient by
\(1-\ii C a^2 b_*\); the limiting filter argument becomes
\(X+\ii C m b_*/16\). The electric pole factor tends to the same limit
and the normalized Gaussian toron weight still tends to \(W/Z\),
since the relative factor is \(O(a^2)\) per mode.
The sign test is now \(\int\Re[W p_6(X+\ii C m b_*/16)^2]\).
It equals \(I<0\) at zero, while its highest coefficient, of degree twelve
in \(C\), is \((m/16)^{12}\int\Re(W)b_*^{12}>0\).
For sufficiently large fixed \(C\) the same two-probe witness reverses sign.
This says nothing about positivity of the full Gram for that nonlocal phase.

The distinction is between negative directions in a prescribed quadratic
lattice model, robustness to a specified class of local phase choices, and
the unaddressed full non-Gaussian or continuum reflection problem.

\paragraph{Data availability.} No new empirical data are used. The manuscript source, supplementary numerical certificates, and their supplied audit records accompany the paper.
\paragraph{AI disclosure.} This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.


\begin{thebibliography}{9}
\bibitem{KU} Y.~Kikukawa and K.~Usui, Reflection positivity of free overlap
fermions, \href{https://arxiv.org/abs/1005.3751}{arXiv:1005.3751}.
\bibitem{LS} Z.~Lu and S.-H.~Shao, On reflection positivity of lattice chiral fermions,
\href{https://arxiv.org/html/2611.20084v1\#S3.SS2}{arXiv:2611.20084, Sec.~3.2}.
\bibitem{NN} R.~Narayanan and H.~Neuberger, Anomaly free U(1) chiral gauge theories on a two dimensional torus, \href{https://arxiv.org/abs/hep-th/9603204}{arXiv:hep-th/9603204}.
\bibitem{FSW} T.~Fujiwara, H.~Suzuki and K.~Wu, Axial anomaly in lattice
Abelian gauge theory in arbitrary dimensions,
\href{https://arxiv.org/abs/hep-lat/9906016}{arXiv:hep-lat/9906016}.
\bibitem{Luscher} M.~L\"uscher, Abelian chiral gauge theories on the lattice
with exact gauge invariance,
\href{https://arxiv.org/abs/hep-lat/9811032}{arXiv:hep-lat/9811032}.
\end{thebibliography}
\end{document}